\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\N}{\mathcal N}
\newcommand{\Dd}{\Delta}
\newcommand{\cc}{\ast}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\begin{document}
\title{Dexter upper ideals and modern Tamari intervals: a proof of a conjecture of Chapoton}
\hypersetup{pdftitle={Dexter upper ideals and modern Tamari intervals: a proof of a conjecture of Chapoton},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
Chapoton introduced the dexter order on Dyck paths and a bijection $\kappa$ from Dyck paths to binary trees, and conjectured that the number of modern intervals with minimum $\kappa(w)$ in the Tamari lattice is the size of the upper ideal with minimum $w$ in the dexter order. We prove this conjecture. Both numbers are the value at $1$ of a polynomial that is defined by a simple recursion. The proof is formalized in Lean~4.
\end{abstract}

\section{Introduction}
A Dyck path of size $n$ is a word with $n$ letters $1$ (up steps) and $n$ letters $0$ (down steps) in which every prefix has at least as many letters $1$ as letters $0$. A \emph{subpath} of a Dyck path is a factor of the form $1y0$, where $y$ is a Dyck path. A subpath $z$ of $w$ is \emph{movable} if it is preceded in $w$ by the letter $0$ and if it is a suffix of $w$ or is followed by the letter $1$. If $z$ is movable and $i\ge1$ is at most the number of consecutive letters $0$ just before $z$, then we can exchange $z$ with the $i$ letters $0$ before it. Chapoton \cite{cha} proved that these moves are the covering relations of a partial order on the Dyck paths of size $n$, and called it the \emph{dexter order}.

Let $Y_1$ be the binary tree with one vertex. The Tamari order on the planar binary trees with $n$ vertices is generated by the rotations $(ab)c\to a(bc)$. Rognerud \cite{rog} calls an interval $[s,t]$ of the Tamari lattice \emph{modern} if its \emph{rise} is an interval, that is, if $s'\le t'$, where $s'$ is $Y_1$ with $s$ grafted on the left leaf and $t'$ is $Y_1$ with $t$ grafted on the right leaf. Chapoton proved that the number of all intervals of the dexter order on the Dyck paths of size $n$ is the number of modern intervals of the Tamari lattice of the trees with $n$ vertices \cite[Theorem~6.1]{cha}, and conjectured a refinement. It uses the following bijection $\kappa$ from Dyck paths to binary trees \cite[Section~6.1]{cha}. The empty path is sent to the tree without vertices. If $w=1w'0$ for a Dyck path $w'$, then $\kappa(w)$ is $\kappa(w')$ with one more vertex on the rightmost leaf. Otherwise $w=w_1w_2$, where $w_2$ is the last block of $w$, and $\kappa(w)$ is $\kappa(w_2)$ with $\kappa(w_1)$ grafted on the second leaf from the right.

\begin{theorem}[{\cite[Conjecture~6.4]{cha}}]\label{thm:main}
Let $w$ be a Dyck path. The number of modern intervals with minimum $\kappa(w)$ in the Tamari lattice is the number of Dyck paths $u$ with $w\le u$ in the dexter order.
\end{theorem}

We prove more. Every nonempty Dyck path $w$ is in a unique way of the form
\begin{equation}\label{eq:seq}
 w=w_0\,1\,w_1\,1\,w_2\,1\cdots1\,w_k\,1\,0^{k+1}
\end{equation}
with $k\ge0$ and Dyck paths $w_0,\dots,w_k$. Here $w_0$ is $w$ without its last block, and the rest is the level-decomposition of the last block \cite[Proposition~2.1]{cha}. For a polynomial $p\in\mathbb Z[x]$ let
\[
 \Dd p=\frac{p(x)-p(1)}{x-1},\qquad \N p=x(p+\Dd p),
\]
so that $\N(x^k)=x+x^2+\dots+x^{k+1}$. We define a polynomial $P_w$ for every Dyck path $w$ by $P_\emptyset=1$ and
\begin{equation}\label{eq:P}
 P_w=\N(P_{w_0})\prod_{i=1}^kxP_{w_i}.
\end{equation}

\begin{theorem}\label{thm:formula}
Let $w$ be a Dyck path.

\textup{(a)} The number of Dyck paths $u$ with $w\le u$ in the dexter order is $P_w(1)$.

\textup{(b)} We have $\sum_tx^{r(t)}=P_w(x)$, where the sum is over all $t$ such that $[\kappa(w),t]$ is a modern interval of the Tamari lattice, and $r(t)$ is the number of vertices on the rightmost branch of $t$.
\end{theorem}

Theorem~\ref{thm:main} follows from (a) and from (b) with $x=1$.

\begin{example}
We have $P_{10}=\N(1)=x$, $P_{1010}=\N(x)=x+x^2$, and $P_{1100}=\N(1)\cdot x=x^2$. So the upper ideals of $1010$ and $1100$ have $2$ elements and $1$ element. For $w=101010$ we get $P_w=\N(x+x^2)=2x+2x^2+x^3$, and all five Dyck paths of size $3$ are in the upper ideal of the minimum $101010$.
\end{example}

\section{The dexter order}\label{sec:dexter}
\subsection*{Sequences}
By \eqref{eq:seq} we identify a Dyck path $w$ with the sequence $(w_0,\dots,w_k)$ of smaller Dyck paths, and the empty path with the empty sequence $\emptyset$. So a finite sequence of Dyck paths is again a Dyck path. We write $p\cc q$ for the concatenation of two sequences, which is not the concatenation of the words. The size of $(w_0,\dots,w_k)$ is $k+1$ plus the sizes of the $w_i$, and the size is additive for $\cc$. The number of entries of a sequence $p$ is the number of letters $0$ at the end of the word, and if $p$ has $j$ entries, then for all $q$
\begin{equation}\label{eq:word}
 \text{the word of }p\cc q\text{ is }p^\circ\,q\,0^j,
\end{equation}
where the word $p^\circ$ depends only on $p$.

\begin{lemma}\label{lem:cover}
Let $w=(w_0,\dots,w_k)$. The Dyck paths that cover $w$ in the dexter order are
\begin{enumerate}
\item[\textup{(i)}] $p\cc(q,w_1,\dots,w_k)$ for all $p\ne\emptyset$ and $q$ with $w_0=p\cc q$, and
\item[\textup{(ii)}] the sequences that we get from $w$ if we replace one entry $w_i$ by a Dyck path that covers it.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $z$ be a movable subpath of $w$. If $z$ is a suffix of $w$, then $z$ is the last block of $w$, and by \eqref{eq:word} the choice of $i$ letters $0$ at the end of $w_0$ is the choice of $p$ with $i$ entries and $w_0=p\cc q$. The new word is $p^\circ\,q\,z\,0^i$. The word $q\,z$ is the sequence $(q,w_1,\dots,w_k)$, and we get (i). If $z$ is followed by the letter $1$, then $z$ is a factor of one of the words $w_i$: it does not start with one of the letters $1$ that are displayed in \eqref{eq:seq}, because the subpaths that start there end in the final run $0^{k+1}$, and it does not contain such a letter in its interior. Otherwise, let the first such letter be the one after $w_i$. Then $z$ starts in $w_i$, where the height is at least the height before this letter, but $z$ stays strictly above its starting height. Since every $w_i$ is followed by the letter $1$ in $w$, the subpath $z$ is movable in $w$ if and only if it is movable in $w_i$, and the letters $0$ just before $z$ are in $w_i$. We get (ii).
\end{proof}

We write $u\le v$ for the dexter order. For sequences $s=(s_1,\dots,s_m)$ and $t=(t_1,\dots,t_m)$ of the same length let $s\preceq t$ if $s_i\le t_i$ for all $i$. By (ii), $s\preceq t$ implies $s\le t$. Comparable paths have the same size.

\begin{lemma}\label{lem:up}
\textup{(a)} Let $p\ne\emptyset$. Then $p\cc q\le u$ if and only if $u=p'\cc q'$ with $p\le p'$ and $q\preceq q'$.

\textup{(b)} Let $a$ be a Dyck path. Then $(a)\le u$ if and only if $u=(a')$ with $a\le a'$, or $u=p'\cc(q')$ such that there are $p\ne\emptyset$ and $q$ with $a\le p\cc q$, $p\le p'$, and $q\le q'$.
\end{lemma}
\begin{proof}
A cover of $p'\cc q'$ with $p'\ne\emptyset$ changes, by Lemma~\ref{lem:cover}, either $p'$ to a cover of $p'$ or one entry of $q'$ to a cover of this entry. This gives (a). For (b), we start with $(a)$. As long as we use only (ii), we get $(a')$ with $a\le a'$. The first use of (i) changes $(p\cc q)$ to $p\cc(q)$ with $p\neq\emptyset$. After this, (a) applies.
\end{proof}

\subsection*{A recursion for the upper ideals}
Let $d(w)$ be the number of $u$ with $w\le u$. For a sequence $t=(t_1,\dots,t_m)$ let $d'(t)=\prod_id(t_i)$ be the number of $t'$ with $t\preceq t'$. A \emph{context} is a finite list $F=(t^{(1)},\dots,t^{(r)})$ of Dyck paths. For a Dyck path $c$ let $F[c]=c$ if $r=0$, and $F[c]=(t^{(2)},\dots,t^{(r)})[(c)\cc t^{(1)}]$ if $r\ge1$. By (ii), $c\le c'$ implies $F[c]\le F[c']$. Let $J(a;F)$ be the set of all pairs $(p',q')$ such that there are Dyck paths $p\ne\emptyset$ and $c$ with
\[
 a\le p\cc c,\qquad p\le p',\qquad F[c]\le q'.
\]

\begin{lemma}\label{lem:count}
We have $d((a)\cc t)=d((a))\,d'(t)$ and $d((a))=d(a)+|J(a;\,)|$, where the context in $J(a;\,)$ is empty.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:up}(a), $p'$ and $q'$ are determined by $u$, since the number of entries of $q'$ is that of $q$. In Lemma~\ref{lem:up}(b), $u$ determines $a'$ or $(p',q')$, and the two cases exclude each other since $p'\ne\emptyset$.
\end{proof}

\begin{lemma}\label{lem:J}
We have $J(\emptyset;F)=\emptyset$. Let $a=(b)\cc t$ and $F=(t^{(1)},\dots,t^{(r)})$. Then $J(a;F)$ is the disjoint union of $J(b;t,t^{(1)},\dots,t^{(r)})$ and the sets
\[
 A(t_1,t_2)=\{p':(b)\cc t_1\le p'\}\times\{q':F[t_2]\le q'\}
\]
for all $t_1,t_2$ with $t=t_1\cc t_2$.
\end{lemma}
\begin{proof}
The first statement is clear. Let $(t,F)=(t,t^{(1)},\dots,t^{(r)})$, so that $(t,F)[c]=F[(c)\cc t]$.

All these sets are contained in $J(a;F)$: for $A(t_1,t_2)$ take $p=(b)\cc t_1$ and $c=t_2$. If $b\le p\cc c$ with $p\ne\emptyset$, then $a\le(p\cc c)\cc t\le p\cc(c)\cc t$, and so the pairs in $J(b;t,F)$ are in $J(a;F)$.

Conversely, let $(p',q')\in J(a;F)$, and let $p$ and $c$ be as in the definition. By Lemma~\ref{lem:up}(a), $p\cc c=z\cc t'$ with $(b)\le z$ and $t\preceq t'$. There are two cases.

If $p=z\cc e$ and $t'=e\cc c$, then we cut $t$ in the same way: $t=t_1\cc t_2$ with $t_1\preceq e$ and $t_2\preceq c$. So $(b)\cc t_1\le p\le p'$ and $F[t_2]\le F[c]\le q'$, and $(p',q')\in A(t_1,t_2)$.

Otherwise $z=p\cc e$ and $c=e\cc t'$ with $e\ne\emptyset$. Then $z$ has at least two entries, and by Lemma~\ref{lem:up}(b) there are $p_1\ne\emptyset$ and $q_1$ with $b\le p_1\cc q_1$, $z=p_1'\cc(q_1')$, $p_1\le p_1'$, and $q_1\le q_1'$. So $e=e'\cc(q_1')$ and $p_1'=p\cc e'$. We put $c_1=e'\cc q_1$. Then $b\le p_1\cc q_1\le p_1'\cc q_1=p\cc c_1$. Moreover,
\[
 (c_1)\cc t=(e'\cc q_1)\cc t\le e'\cc(q_1)\cc t\le e'\cc(q_1')\cc t'=c,
\]
where the first relation is an equality if $e'=\emptyset$. So $F[(c_1)\cc t]\le F[c]\le q'$, and $(p',q')\in J(b;t,F)$.

The union is disjoint because of the sizes. In $A(t_1,t_2)$, the size of $p'$ is the size of $(b)\cc t_1$, which is greater than the size of $b$ and determines $t_1$. In $J(b;t,F)$, the size of $p'$ is at most the size of $b$.
\end{proof}

\subsection*{Polynomials}
For a sequence $t=(t_1,\dots,t_m)$ let $Q_t=\prod_ixP_{t_i}$. So $P_{(a)\cc t}=\N(P_a)Q_t$ by \eqref{eq:P}. The operators $\Dd$ and $\N$ are linear. For all polynomials $f$ and $g$ we have
\begin{equation}\label{eq:rules}
 \Dd(fg)=g\,\Dd f+f(1)\,\Dd g,\qquad \Dd(\N f)=\N(\Dd f)+(\N f)(1).
\end{equation}
The first rule is clear. It gives $\Dd(xf)=x\Dd f+f(1)$, and with $f+\Dd f$ in place of $f$ we get the second rule, since $(\N f)(1)=f(1)+(\Dd f)(1)$.

\begin{lemma}\label{lem:S}
For every sequence $t$ we have $Q_t+\Dd Q_t=\sum_{t=t_1\cc t_2}Q_{t_1}(1)P_{t_2}$.
\end{lemma}
\begin{proof}
We use induction on the number of entries. For $t=\emptyset$ both sides are $1$. Let $t=(c)\cc s$. By \eqref{eq:rules},
\[
 Q_t+\Dd Q_t=xP_cQ_s+\bigl(x\Dd P_c+P_c(1)\bigr)Q_s+P_c(1)\Dd Q_s=\N(P_c)Q_s+P_c(1)\,(Q_s+\Dd Q_s).
\]
The first summand is $P_t$, which is the term with $t_1=\emptyset$. The other summand gives the terms with $t_1\neq\emptyset$ by induction.
\end{proof}

For a context $F=(t^{(1)},\dots,t^{(r)})$ we define a linear functional by $L_F(f)=f(1)$ if $r=0$, and $L_F(f)=L_{(t^{(2)},\dots,t^{(r)})}(\N(f)Q_{t^{(1)}})$ if $r\ge1$. Then $P_{F[c]}(1)=L_F(P_c)$.

\begin{proof}[Proof of Theorem~\ref{thm:formula}\textup{(a)}]
We show $d(w)=P_w(1)$ by induction on the size of $w$. The case $w=\emptyset$ is clear. Let $n$ be the size of $w\neq\emptyset$, and assume the statement for all smaller sizes. We first show that
\begin{equation}\label{eq:J}
 |J(a;F)|=L_F(\Dd P_a)
\end{equation}
if the size of $F[a]$ is less than $n$. We use induction on $a$. For $a=\emptyset$ both sides are $0$. Let $a=(b)\cc t$. The path $(t,F)[b]=F[a]$ has the same size as before, and so \eqref{eq:J} holds for $J(b;t,F)$. If $t=t_1\cc t_2$, then $(b)\cc t_1$ and $F[t_2]$ are not larger than $F[a]$. So Lemmas~\ref{lem:J} and~\ref{lem:S} give
\begin{align*}
 |J(a;F)|&=\sum_{t=t_1\cc t_2}(\N P_b)(1)\,Q_{t_1}(1)\,L_F(P_{t_2})+L_F\bigl(\N(\Dd P_b)Q_t\bigr)\\
 &=L_F\bigl((\N P_b)(1)(Q_t+\Dd Q_t)+\N(\Dd P_b)Q_t\bigr).
\end{align*}
By \eqref{eq:rules}, the argument of $L_F$ is $\Dd(\N(P_b)Q_t)=\Dd P_a$.

Now let $w=(a)\cc t$. The size of $a$ and the sizes of the entries of $t$ are less than $n$. By Lemma~\ref{lem:count} and \eqref{eq:J} with the empty context,
\[
 d(w)=\bigl(P_a(1)+(\Dd P_a)(1)\bigr)\,Q_t(1)=(\N P_a)(1)\,Q_t(1)=P_w(1).\qedhere
\]
\end{proof}

\section{The Tamari lattice}\label{sec:tamari}
We also identify a binary tree with a sequence: if $v_1,\dots,v_m$ are the vertices on the rightmost branch, from the root on, then the tree is the sequence $(\lambda_1,\dots,\lambda_m)$ of the left subtrees of these vertices. So $m=r(t)$, and the tree with left subtree $a$ and right subtree $b$ is $(a)\cc b$. The size is the number of vertices. In this notation, the definition of $\kappa$ says that $\kappa(1w'0)=\kappa(w')\cc(\emptyset)$, and that $\kappa(w_1w_2)=\kappa(w')\cc(\kappa(w_1))$ if the last block is $w_2=1w'0$. In \eqref{eq:seq}, the Dyck path $w'$ is the sequence $(w_1,\dots,w_k)$. So $\kappa$ is the recursive reversal of sequences,
\begin{equation}\label{eq:kappa}
 \kappa(\emptyset)=\emptyset,\qquad \kappa((w_0,\dots,w_k))=(\kappa(w_k),\dots,\kappa(w_1),\kappa(w_0)).
\end{equation}

\begin{lemma}\label{lem:tamari}
In the Tamari order, $(l)\cc r\le t$ if and only if $t=p\cc(q)\cc t'$ with $l\le p\cc q$ and $r\le t'$.
\end{lemma}
\begin{proof}
A rotation $(ab)c\to a(bc)$ replaces, in $t$ or in an entry at some level, an entry $(a)\cc b$ by the two entries $a,b$. By repeated rotations, $(p\cc q)\cc t'\le p\cc(q)\cc t'$. This gives one direction. For the other direction, let $R$ be the relation on trees that is defined recursively by the condition of the lemma, and by $\emptyset\mathrel R t$ if and only if $t=\emptyset$. It is reflexive (take $p=\emptyset$). So it suffices to show that if $s\to s'$ is a rotation and $s'\mathrel Rt$, then $s\mathrel Rt$. If the rotation is in $l$ or in $r$, this follows by induction. Let $s=((a)\cc b)\cc c$ and $s'=(a)\cc(b)\cc c$, where $(\cdot)$ denotes a sequence with one entry. Then $t=p\cc(q)\cc p_2\cc(q_2)\cc t'$ with $a\mathrel Rp\cc q$, $b\mathrel Rp_2\cc q_2$, and $c\mathrel Rt'$. So $(a)\cc b\mathrel Rp\cc(q)\cc p_2\cc q_2$, and $s\mathrel Rt$.
\end{proof}

The rise of $[s,t]$ is $[(s),(\emptyset)\cc t]$. By Lemma~\ref{lem:tamari}, for $s\ne\emptyset$,
\begin{equation}\label{eq:rise}
 (s)\le(\emptyset)\cc t\iff t=p\cc(q)\text{ with }s\le(\emptyset)\cc p\cc q .
\end{equation}

\begin{lemma}\label{lem:modern}
\textup{(a)} The interval $[\emptyset,\emptyset]$ is modern.

\textup{(b)} The pair $[(l),t]$ is a modern interval if and only if $t=p\cc(q)$ such that $[l,p\cc q]$ is a modern interval.

\textup{(c)} Let $r\ne\emptyset$. The pair $[(l)\cc r,t]$ is a modern interval if and only if $t=u\cc(\emptyset)\cc y$ such that $[l,u]$ and $[r,y]$ are modern intervals.
\end{lemma}
\begin{proof}
Part (a) is clear. For (b), $(l)\le t$ means $t=p\cc(q)$ with $l\le p\cc q$, and then \eqref{eq:rise} for $s=(l)$ is $(l)\le(\emptyset)\cc(p\cc q)$. These are the two conditions for $[l,p\cc q]$.

For (c), let $[(l)\cc r,t]$ be a modern interval. Then $t=p\cc(q)\cc y$ with $l\le p\cc q$ and $r\le y$. So $y\ne\emptyset$, and we write $y=p_2\cc(q_2)$. By \eqref{eq:rise}, $(l)\cc r\le(\emptyset)\cc p\cc(q)\cc p_2\cc q_2$. So by Lemma~\ref{lem:tamari}
\[
 (\emptyset)\cc p\cc(q)\cc p_2\cc q_2=p_3\cc(q_3)\cc y'\quad\text{with }l\le p_3\cc q_3,\ r\le y'.
\]
The size of $y'$ is the size of $r$, and this is the size of $y$, which is the size of $p_2\cc q_2$ plus $1$. So the final part $y'$ is longer than $p_2\cc q_2$. Hence $y'$ ends with $(q)\cc p_2\cc q_2$, and by the sizes $q=\emptyset$ and $y'=(\emptyset)\cc p_2\cc q_2$. So $r\le(\emptyset)\cc p_2\cc q_2$, and $[r,y]$ is modern by \eqref{eq:rise}. Moreover, $l\le p\cc q=p$ and $(\emptyset)\cc p=p_3\cc(q_3)$ with $l\le p_3\cc q_3$. So $(l)\le(\emptyset)\cc p$ by Lemma~\ref{lem:tamari}, and $[l,p]$ is modern. This is the claim with $u=p$.

Conversely, let $[l,u]$ and $[r,y]$ be modern, and let $t=u\cc(\emptyset)\cc y$. Then $(l)\cc r\le t$ by Lemma~\ref{lem:tamari} with $p=u$ and $q=\emptyset$. By \eqref{eq:rise}, $y=p_2\cc(q_2)$ with $r\le(\emptyset)\cc p_2\cc q_2$, and $(l)\le(\emptyset)\cc u$ means $(\emptyset)\cc u=p_3\cc(q_3)$ with $l\le p_3\cc q_3$. So
\[
 (l)\cc r\le p_3\cc(q_3)\cc(\emptyset)\cc p_2\cc q_2=(\emptyset)\cc\bigl(u\cc(\emptyset)\cc p_2\bigr)\cc q_2,
\]
and the rise of $[(l)\cc r,t]$ is an interval by \eqref{eq:rise}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}\textup{(b)}]
For a tree $s$ let $G_s=\sum_tx^{r(t)}$, where the sum is over all $t$ such that $[s,t]$ is a modern interval. Then $G_\emptyset=1$. In Lemma~\ref{lem:modern}(b), $t$ determines $p$ and $q$. If $r(p\cc q)=k$, then the possible values of $r(p\cc(q))$ are $1,\dots,k+1$, each for one way to cut the sequence $p\cc q$. So $G_{(l)}=\N(G_l)$. In Lemma~\ref{lem:modern}(c), $t$ determines $u$ and $y$, because the size of $y$ is the size of $r$. So $G_{(l)\cc r}=xG_lG_r$ for $r\neq\emptyset$. Together,
\[
 G_{(\lambda_1,\dots,\lambda_m)}=xG_{\lambda_1}\cdots xG_{\lambda_{m-1}}\cdot\N(G_{\lambda_m}).
\]
By \eqref{eq:kappa} and \eqref{eq:P}, $G_{\kappa(w)}=P_w$ follows by induction on the size of $w$.
\end{proof}

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorem~\ref{thm:main} is formalized in Lean~4. The files are in the commit \texttt{713e06c897a580}\allowbreak\texttt{303535e0b04e7}\allowbreak\texttt{254258a28fd6d} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main definitions and the main statement are as follows, with some symbols written in ASCII. The type \texttt{DyckWord} is from Mathlib, \texttt{y.nest} is $1y0$, and \texttt{T} is the type of binary trees with the constructors \texttt{nil} and \texttt{node}.
\end{sloppypar}
{\small
\begin{verbatim}
def Cover (w w' : DyckWord) : Prop :=
  exists (A C : List DyckStep) (y : DyckWord) (i : Nat),
    0 < i /\ (C = [] \/ exists C', C = U :: C') /\
    w.toList = A ++ List.replicate i D ++ y.nest.toList ++ C /\
    w'.toList = A ++ y.nest.toList ++ List.replicate i D ++ C

def DexterLE : DyckWord -> DyckWord -> Prop := ReflTransGen Cover

inductive Rot : T -> T -> Prop
  | rot (a b c : T) : Rot (node (node a b) c) (node a (node b c))
  | left {a a' : T} (c : T) : Rot a a' -> Rot (node a c) (node a' c)
  | right (a : T) {c c' : T} : Rot c c' -> Rot (node a c) (node a c')

abbrev Tam : T -> T -> Prop := ReflTransGen Rot

def Modern (s t : T) : Prop :=
  Tam s t /\ Tam (node s nil) (node nil t)

theorem chapoton_conjecture (w : DyckWord) :
    {w' | DexterLE w w'}.ncard = {t | Modern (kap w) t}.ncard
\end{verbatim}
}
Here \texttt{kap} is the bijection $\kappa$. The theorems \texttt{kap\_zero}, \texttt{kap\_nest}, and \texttt{kap\_add\_nest} in \path{Proofs/DexMain.lean} say that it satisfies the recursive definition of Chapoton, and \texttt{kap\_bijective} says that it is a bijection. Both sets are finite, since comparable objects have the same size (\texttt{fin\_U} and \texttt{mem\_mods}).

The formal proof follows Sections~\ref{sec:dexter} and~\ref{sec:tamari}. Theorem~\ref{thm:formula} is contained in \texttt{d\_eq}, \texttt{G\_kappa}, and \texttt{mem\_mods}; these are stated for the trees that encode the Dyck paths by \eqref{eq:seq}. The file \path{Proofs/Check/Dexter.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. Before the proof, we checked Theorem~\ref{thm:main} with a separate program for all Dyck paths of size at most $8$.

We searched for earlier proofs on 26 December 2026 (arXiv, GitHub, the web, and papers that cite \cite{cha}) and did not find any.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}